\documentclass[10pt]{article}
\usepackage[paperwidth=184mm,paperheight=255mm,top=18.5mm,bottom=17.5mm,left=17mm,right=17mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,amsthm}
\usepackage[svgnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{microtype}
\usepackage{url}
\usepackage{hyperref}
\definecolor{ink}{HTML}{162D3D}
\definecolor{accent}{HTML}{006D68}
\definecolor{paper}{HTML}{EBF5F2}
\definecolor{note}{HTML}{465F6B}
\definecolor{line}{HTML}{B7CECB}
\definecolor{gold}{HTML}{A55312}
\hypersetup{unicode=true,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={Entanglement gain without a finite-dimensional maximizer},pdfauthor={Qizheng Duan},pdfdisplaydoctitle=true}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\,d}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\URL}[2]{\href{#1}{#2}}

\newcommand{\src}[1]{\hyperlink{ref#1}{\textcolor{accent}{[#1]}}}
\newcommand{\refrow}[2]{\par\noindent\hypertarget{ref#1}{\makebox[6mm][l]{\textbf{\color{accent}#1}}}\begin{minipage}[t]{\dimexpr\linewidth-6mm}\raggedright#2\end{minipage}\par}
\newcommand{\card}[1]{\par\vspace{2pt}\begingroup\setlength{\fboxsep}{9pt}\colorbox{paper}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep}\color{ink}\setlength{\parskip}{4.5pt}#1\end{minipage}}\endgroup\par\vspace{1pt}}
\newcommand{\Ss}[1]{\par\vspace{4.2pt}\noindent{\sffamily\bfseries\color{accent}\fontsize{11.5}{13.2}\selectfont #1}\par\nobreak\vspace{-2.6pt}}
\newcommand{\sect}[2]{\pdfbookmark[1]{#1. #2}{sec#1}\noindent{\sffamily\bfseries\fontsize{17.6}{20.4}\selectfont\textcolor{accent}{#1}\hspace{9pt}\textcolor{ink}{#2}}\par\nobreak\vspace{2pt}}
\newcommand{\muted}[1]{{\small\sffamily\color{note}#1}}
\newcommand{\pageend}[1]{\par\typeout{ENDPAGE #1 p=\thepage, used=\the\pagetotal, goal=\the\pagegoal}\newpage}
\begin{document}
\color{ink}
\fontsize{11.26}{14.50}\selectfont
\setlength{\abovedisplayskip}{4.2pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{4.2pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2.2pt plus 1pt}
\setlength{\belowdisplayshortskip}{3.5pt plus 1pt}
\newcommand{\lo}{\mathrm{L}}
\newcommand{\hi}{\mathrm{H}}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\av}{\operatorname{av}}
\newcommand{\op}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\ran}{\operatorname{ran}}
\pdfbookmark[1]{Result and scope}{first}
{\sffamily\bfseries\fontsize{21.8}{24.5}\selectfont Entanglement gain without a\\finite-dimensional maximizer\par}
{\sffamily\bfseries\color{accent}\href{https://orcid.org/0009-0000-9292-3790}{Qizheng Duan}}\quad
\muted{\href{mailto:duanqizheng@mail.ustc.edu.cn}{duanqizheng@mail.ustc.edu.cn}}\\[-1pt]
\muted{School of Future Technology, University of Science and Technology of China, Hefei, China}

How large must idle local memories be to achieve the full entanglement gain of a bipartite gate \src{1}--\src{4}? For the fixed gate below, the gains at each memory size form a closed interval. Over all finite sizes the interval is open (Section 13).

\card{\textbf{Theorem.} In $\C^6\otimes\C^6$ form the two unit vectors
\[
 u=\frac{\ket{00}+\ket{11}+\ket{22}}{\sqrt3},\qquad
 v=\frac{\ket{33}+\ket{44}+\ket{55}}{\sqrt3}.
\]
Use the rotation $W$ on their ordered basis and the identity on its orthogonal complement,
\[
 U=W\oplus I_{34},\qquad W=\frac1{37}\begin{pmatrix}-35&12\\-12&-35\end{pmatrix}.
\]
The supremal one-use net gain of $U$ in von Neumann entanglement is
\[
 K=2.56728062889174085980\ldots\ \text{bits}.
\]
No finite input attains $K$. With both memory dimensions bounded by $M$, the maximum $K_M$ satisfies
\[
                    0<K-K_M<75/M^2\quad(M\ge6).
\]
A fixed cap on either memory alone also forces a strictly positive loss.}

\Ss{Exact scope}
For a pure unit vector $\psi$ on $aABb$ let $E(\psi)$ denote the entropy of the reduced state on $aA$, in bits. The active systems $A,B$ are each six-dimensional. Define
\[
 K=\sup_{\substack{\dim a,\dim b<\infty\\ \|\psi\|=1}}
 \left[E\big((I_a\otimes U\otimes I_b)\psi\big)-E(\psi)\right].
\]
Prior entanglement is unrestricted. The gate stays fixed throughout the optimization.

\Ss{Why it works}
A trace inequality forces a projection on the smallest nonzero spectral level of any maximizing input. A partial trace constraint makes the rank fraction at least $1/18$ and at most $0.01148$ simultaneously. To prove sharpness we construct finite inputs with many levels, giving the exceptional bottom level vanishing weight.

\muted{The proof uses Hein\"avaara \src{5}. Sections 2 and 10 specify the constant by exact equations.}
\pageend{opening}
\sect{1}{The action on amplitude matrices}
Write the six labels as $(g,j)$ with $g=0,1$, $j=0,1,2$, in this order. An arbitrary input has a coefficient matrix $C$ with Alice's indices $(g,j,a)$ as rows and Bob's $(g',k,b)$ as columns. We allow any nonzero rectangular complex matrix and divide the state by $\|C\|_2$, its Hilbert--Schmidt norm, for normalization.

For the diagonal group blocks use the normalized partial trace over the three labels,
\[
 \av_g(C)=\frac13\sum_{j=0}^2 C_{gj,gj}.
\]
Each summand is a matrix from Bob's memory coordinates to Alice's. Since $W-I$ divided by three has entries $-24/37$ and $\pm4/37$, even in the computational basis $37U$ has integer entries.

\Ss{A useful decomposition}
Put
\[
 L=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad \ell=\frac16,\qquad
 \binom{X_0}{Y_0}=(I+\ell L)^{-1}\binom{\av_0(C)}{\av_1(C)} .
\]
Write $D_0=(I_3\otimes X_0)\oplus(I_3\otimes Y_0)$ and $O_0=C-D_0$. Then
\[
 \av_0(O_0)=\ell Y_0,\qquad \av_1(O_0)=-\ell X_0 .                   \tag{1}
\]
The gate rotates the column of averages by $W=(\ell L-I)(\ell L+I)^{-1}$ and fixes the part with zero averages. Consequently the output matrix is $C'=O_0-D_0$. Conversely any $D_0$ of this form and $O_0$ satisfying (1) give valid input and output matrices by these formulas.

\Ss{Hermitian dilations}
From now on use natural logarithms and $F(x)=x^2\log x^2$ with $F(0)=0$. Form
\[
 D=\begin{pmatrix}0&D_0\\D_0^*&0\end{pmatrix},\qquad
 O=\begin{pmatrix}0&O_0\\O_0^*&0\end{pmatrix}.
\]
Group both halves by the same active labels. Thus $D=(I_3\otimes X)\oplus(I_3\otimes Y)$, with $X,Y$ the dilations of $X_0,Y_0$. Equation (1) gives $\av_0(O)=\ell Y$ and $\av_1(O)=-\ell X$. Hence $\Tr(DO)=3\ell\Tr(XY-YX)=0$.

The squared Schmidt coefficients are the squared singular values divided by $\|C\|_2^2$. Each dilation has the signed singular values of its upper-right block and possibly extra zeros. Since $\|C'\|_2=\|C\|_2$ and $\Tr(D^2+O^2)=2\|C\|_2^2$, normalization terms cancel. The gain in nats is
\[
 \Delta=\frac{\Tr F(D+O)-\Tr F(D-O)}{\Tr(D^2+O^2)}.                \tag{2}
\]
\pageend{gate}

\sect{2}{Two sharp inequalities in one variable}
For $x,y\in\R$ write $I(x,y)=xy\log|x/y|$ if neither is zero and use its continuous value zero otherwise. Define $r>1$ by
\[
 \log r=\frac{r^2+1}{r^2-1},\qquad
 \alpha=\frac{r\log r}{r^2+1}=\frac{r}{r^2-1},\qquad
 d=8\ell\alpha .
\]
On $(1,\infty)$ the logarithm increases while the quotient decreases from infinity to one. The derivative of $z\log z/(z^2+1)$ changes sign from positive to negative there exactly at $r$. Interchanging the two magnitudes if necessary, we conclude
\[
 I(x,y)\le\alpha(x^2+y^2).
 \tag{3}
\]
The equality cases are $x=ry$ or $y=-rx$. Indeed, a positive left side requires either equal signs with $|x|>|y|$ or opposite signs with $|y|>|x|$. The origin satisfies both relations.

\Ss{The contact points}
Put $g(z)=F(z+1)-F(z-1)$. Section 10 proves that for uniquely specified $c,\lambda,t,s$ the function
\[
 B(z)=c(1+z^2)+\lambda z-d-g(z)
 \tag{4}
\]
is nonnegative on $\R$ and vanishes precisely at $t>1$ and $-s\in(-1,0)$. The values needed in the proof satisfy
\[
 \begin{array}{rclrcl}
  3.3190&<&r<3.3191, & 0.44182&<&d<0.44183,\\
  4.5875&<&t<4.5876, & 0.6128&<&s<0.6129,\\
  7.795&<&\lambda<7.796, & 1.7795&<&c<1.7796 .
 \end{array}
\]
Define the two diagonal factors $\sigma_\hi=\ell/r$ and $\sigma_\lo=-\ell r$ and the two target proportions
\[
 p_\hi=\frac{s+\sigma_\hi}{s+t}\in(0.12749,0.12750),\qquad
 p_\lo=\frac{s+\sigma_\lo}{s+t}\in(0.01147,0.01148).
 \tag{5}
\]
In particular $0<p_\lo<1/18<p_\hi$. Also
\[
 b_*=\frac{p_\hi-1/18}{1/18-p_\lo}\in(1.632,1.633),\qquad r^2>11 .
\]
\card{\textbf{Exact value.} The asserted capacity is $K=c/\log 2$. In Sections 3--5 we show that every finite input has $\Delta<c$. Sections 6--9 prove that $c$ is the supremum.}
\pageend{contacts}

\sect{3}{An upper bound for arbitrary matrices}
Hein\"avaara's tracial joint spectral measure theorem \src{5} provides a single positive measure $\mu$ on $\R^2$ for the Hermitian pair $D,O$. For any $H=xD+yO$, $w=xu+yv$ with $x,y\in\R$ we have
\begin{align}
 \Tr|H|^q&=q(q+1)\int |w|^q\dd\mu\qquad(q>0),\notag\\
 \Tr F(H)&=\int(6F(w)+10w^2)\dd\mu. \tag{6}
\end{align}
Indeed, the theorem uses the transform $f\mapsto\int_0^1(1-z)f(z\,\cdot)/z\dd z$. For $6F+10(\cdot)^2$ use $\int_0^1z(1-z)\dd z=1/6$ and $\int_0^1z(1-z)\log z^2\dd z=-5/18$. All functions satisfy the integrability requirement at zero. We use ordinary trace.

\Ss{The logarithmic cross term}
Polarization gives $\int uv\dd\mu=\Tr(DO)/6=0$. Differentiate (6) for $H=D+yO$ at $y=0$ to obtain
\[
 \Tr[D\log(D^2) O]=6\int uv\log u^2\dd\mu .
 \tag{7}
\]
Use $x\log x^2=0$ at zero. The matrix derivative under the trace is $\Tr[F'(D)O]$. One can approximate the continuous derivative $F'$ uniformly by polynomials on a common compact spectral interval, integrate them to get approximations to $F$, and use cyclicity. On the scalar side, for $|y|\le1$, the derivative integrand is bounded by a constant times $|v|+|u|^3+|v|^3$, integrable by (6). The remaining terms vanish by polarization.

For $u\ne0$ we have $F(u+v)-F(u-v)=u^2 g(v/u)+4uv\log u^2$. Define
\[
 H_0(u,v)=
 \begin{cases}u^2 B(v/u),&u\ne0,\\cv^2,&u=0.\end{cases}
\]
By (4), $H_0$ is nonnegative. At $u=0$ the difference of $F$ terms is zero. Using (6) and (7) we obtain the identity
\begin{align}
 \Tr F(D+O)-\Tr F(D-O)
 &=c\Tr(D^2+O^2)-d\Tr D^2\notag\\
 &\quad+4\Tr[D\log(D^2)O]-6\int H_0\dd\mu . \tag{8}
\end{align}
The terms in $\lambda$ and the quadratic correction in (6) integrate to zero because both are multiples of $uv$.

\muted{This step avoids assuming that $D$ and $O$ commute. Equality in the bound will force that property.}
\pageend{TJSM}

\sect{4}{Consequences of exact equality}
Let $f(x)=x\log |x|$ with $f(0)=0$. Use complete orthonormal eigenbases $a_k,b_l$ of $X,Y$ with eigenvalues $x_k,y_l$. Then
\begin{align*}
 \Tr[f(X)Y-Xf(Y)]
   &=\sum_{k,l}|\langle a_k,b_l\rangle|^2 I(x_k,y_l)\\
   &\le \alpha\Tr(X^2+Y^2)
\end{align*}
by (3). The squared overlaps sum to one along each row and each column. Equality implies that whenever two eigenvectors have nonzero overlap, their eigenvalues satisfy
\[
                  x_k=r y_l\qquad\text{or}\qquad y_l=-r x_k .
 \tag{9}
\]
This holds for any choice of eigenbases, including repeated eigenvalues and kernels.

Using the partial traces in (1) and $D\log D^2=2 f(D)$,
\begin{align*}
 4\Tr[D\log(D^2)O]
 &=24\ell\Tr[f(X)Y-Xf(Y)]\\
 &\le 8\ell\alpha\Tr D^2=d\Tr D^2 .
\end{align*}
Combining this with (8) proves $\Delta\le c$. Equality requires both (9) on every nonzero overlap and $\int H_0\dd\mu=0$.

\Ss{The two lines force commutation}
In equality, $\mu$ is concentrated on $v=tu$ and $v=-su$. At $u=0$ there is a strict gap if $v\ne0$. Set
\[
                     A_1=O-tD,\qquad A_2=O+sD .
\]
Apply (6) at $q=4$ to $A_1+zA_2$. The coefficient of $z^2$ vanishes, since the scalar mixed factor $(v-tu)^2(v+su)^2$ is zero almost everywhere. On the matrix side this gives
\[
 \begin{aligned}
 0&=4\Tr(A_1^2A_2^2)+2\Tr(A_1 A_2 A_1 A_2)\\
  &=2\norm{A_1 A_2}^2+\norm{A_1 A_2+A_2 A_1}^2 ,
 \end{aligned}
\]
by expanding both squared Hilbert--Schmidt norms and using cyclicity of the trace. Hence $A_1 A_2=A_2 A_1=0$ by taking adjoints. Since $s+t>0$, $D,O$ commute. On any joint eigenvector we have $O=tD$ or $O=-sD$ in its one-dimensional restriction. In particular, $O$ vanishes on $\ker D$ and $D$ cannot be zero for a nonzero input.
\pageend{equality}

\sect{5}{The smallest level cannot occur}
Assume equality for some finite input. Choose an eigenvalue $\xi$ of $D$ of smallest strictly positive absolute value, keeping its sign fixed. Define
\[
 V_0=\ker(X-\xi I),\qquad V_1=\ker(Y-\xi I),\qquad
 V=(\C^3\otimes V_0)\oplus(\C^3\otimes V_1).
\]
One summand may be zero. We have $V=\ker(D-\xi I)\ne0$. By commutation $O$ preserves $V$, and the two permitted slopes yield an orthogonal projection
\[
                    P=\frac{O|_V/\xi+s I_V}{s+t}.
\]

\Ss{The two partial traces}
For an eigenvector of $X$ at $\xi$, expand it in an eigenbasis of $Y$. Every nonzero component satisfies (9). The option $y_l=\xi/r$ is impossible by minimality. Thus $Y$ acts on $V_0$ as $-r\xi I$. Likewise $X$ acts on $V_1$ as $r\xi I$, since the other choice $x_k=-\xi/r$ is impossible.

Let $J_{gj}:V_g\to V$ be the inclusion at coordinate $g,j$. Equation (1) after dilation therefore gives, for each $g$,
\[
 \frac13\sum_{j=0}^2 J_{gj}^* O J_{gj}
     =-\ell r\xi I_{V_g},\qquad
 \sum_{j=0}^2 J_{gj}^*P J_{gj}=3p_\lo I_{V_g},\qquad
 p_\lo=\frac{s-\ell r}{s+t}.
\]
Individual diagonal blocks of $P$ need not be scalar. Their sum is what the rotation prescribes.

\card{\textbf{Rank contradiction.} The three terms in each sum for $P$ have rank at most $\rank P$. Since $p_\lo>0$, we have $\dim V_g\le3\rank P$. Taking the full trace also gives $\rank P=p_\lo\dim V$. Consequently
\[
  0<\dim V=3(\dim V_0+\dim V_1)
   \le 18\rank P=18p_\lo\dim V<\dim V,
\]
an impossibility. Every finite input has a strict loss.}

\Ss{A cap on one side}
If $\dim b\le M$, a Schmidt decomposition across $a:ABb$ compresses $a$ into dimension at most $36M$. The local isometry commutes with $U$ and preserves both entropies. Padding now gives a single compact domain on which the gain is continuous. The capped maximum therefore has a strict loss. The same argument applies with the two parties exchanged.

\muted{The contradiction alone would leave open the possibility that the upper bound is too large. The next four sections prove that it is the actual supremum.}
\pageend{rank}

\sect{6}{Constructing finite inputs}
The smallest level obstructs equality. To make its contribution negligible we use longer sequences of spectral levels. Fix an integer $N\ge0$, set $n_0=3$, and choose $n_i$ as a nearest multiple of three to $b_* n_{i-1}$ for $1\le i\le N$. If present, the next values are $6,9,15,24$. We have
\[
 1.46\le n_i/n_{i-1}\le2,\qquad
 n_i/n_{i-1}<1.8 \quad (i\ge2).
\]
Indeed for $n_{i-1}\ge9$ the ratio error is at most $1/6$, and the two earlier ratios are explicit. Both memory dimensions will be $D_*=2\sum_{i=0}^N n_i<6.35n_N$.

\Ss{High and low coordinates}
Take the diagonal matrices
\[
 T=\bigoplus_{i=0}^N r^i I_{n_i},\qquad
 X_0=\begin{pmatrix}rT&0\\0&-T\end{pmatrix},\qquad
 Y_0=\begin{pmatrix}T&0\\0&rT\end{pmatrix}.
\]
Use these in $D_0$ on page 2. For each active label call a coordinate from $rT$ high and a coordinate from $\pm T$ low. Group coordinates by absolute magnitude $r^i$. The counts \emph{per active label} at a level are denoted by $A,B_0$, and $m_i=A+B_0$.
\[
\begin{array}{lccc}
\toprule
\text{Level}&A\text{ high}&B_0\text{ low}&\text{Total dimension}\\
\midrule
0&0&n_0&6n_0\\
1\le i\le N&n_{i-1}&n_i&6(n_{i-1}+n_i)\\
N+1&n_N&0&6 n_N\\
\bottomrule
\end{array}
\]

\Ss{What to build on each level}
We will take a Hermitian $Z$ preserving the levels and set $O_0=D_0 Z$, so $C=D_0(I+Z)$ and $C'=D_0(Z-I)$. Within a level order the high coordinates first at each label. It suffices that the two averages of $Z_i$ are each $\diag(\sigma_\hi I_A,\sigma_\lo I_{B_0})$. For example on the first sector $X_0$ has entries $rT$, so multiplication by $\sigma_\hi=\ell/r$ gives $\ell T$, as required in (1). On its other sector $(-T)\sigma_\lo=\ell rT$. Similarly $Y_0$ gives $-\ell X_0$.

We seek a projection $P_i$ and a real number $e_i$ with
\[
\begin{aligned}
 \av_g(P_i)&=\diag(q_\hi I_A,q_\lo I_{B_0}),\quad
     q_\hi=p_\hi-e_i,\quad q_\lo=p_\lo-e_i,\\
 Z_i&=(s+t)P_i-s I+(s+t)e_i I.                                 
\end{aligned}\tag{10}
\]
Then $Z_i$ has exactly the required averages. The two possible eigenvalues of $Z_i$ are the two contact points shifted by the same amount $(s+t)e_i$.
\pageend{layers}

\sect{7}{Six projections in two groups}
Fix a level and write $m=m_i$. The rank $h$ for $P_i$ will be chosen as follows.

\Ss{Bottom and interior}
For $B_0>0$ use
\[
 h=m/3,\qquad e_i=(A p_\hi+B_0p_\lo)/m-1/18.                   \tag{11}
\]
Thus $Aq_\hi+B_0q_\lo=m/18=h/6$. In the interior,
\[
 e_i=(1/18-p_\lo)(b_* A-B_0)/m,\qquad |b_* A-B_0|\le3/2.
\]
Since $A/m\le5/12$ also holds at the bottom,
$q_\lo=1/18-(A/m)(p_\hi-p_\lo)>0$ by (5). The high weight is larger. In the interior $A\le B_0\le 2A$, so $h\le A\le 3h/2$.

\Ss{Top}
For $B_0=0$ take $A=m=n_N$ and
\[
 h=\text{a nearest integer to }6 A p_\hi,\qquad e_i=p_\hi-h/(6A). \tag{12}
\]
As $2A/3$ is integral and $2/3<6p_\hi<1$, we have $2A/3\le h\le A$ and again $h\le A\le3h/2$. Here $Aq_\hi=h/6$, and there are no low coordinates. The formal $q_\lo$ can be negative at the top and is never used there.

\Ss{The projection recipe}
For each level we need six projections $R_{gj}$ on $\C^h$ satisfying
\[
 \sum_{j=0}^2\rank R_{gj}=A\quad(g=0,1),\qquad
 \sum_{g,j} R_{gj}=(2A/h)I .
\]
At the bottom take all six zero. Otherwise set $a=2(A-h)\in[0,h]$. For $l=0,\ldots,h-1$ take diagonal matrices with entries
\[
 S_l=\frac{l-(h-1)/2}{h},\qquad T'_l=-S_{(l-a)\bmod h},\qquad Q_l=[l<a].
\]
Then $S+T'+Q=(a/h)I$. The spectra of $S,T'$ are symmetric about zero. Write $I+S$ as a sum of two projections by pairing entries $u,-u$ and using the rank-one projections onto
\[
            \left(\sqrt{(1+u)/2},\,\pm\sqrt{(1-u)/2}\right).
\]
An unpaired zero uses the identity and zero. Do likewise for $I+T'$. Each pair has rank sum $h$. Split $Q$ into two orthogonal projections of rank $A-h$. Assign one pair and one piece of $Q$ to each group. This gives the required sums.

\muted{The cyclic five-projection recipe before the split is related to \src{6}--\src{8}. No projection existence theorem is needed here.}
\pageend{recipe}

\sect{8}{The isometry and the exact deficit}
For fixed $g$ split the high space $\C^A$ into three orthogonal slices of dimensions $\rank R_{gj}$. If $B_0>0$, split the low space $\C^{B_0}$ into three orthogonal slices of dimensions $h-\rank R_{gj}$. The sums of these dimensions are $A$ and $3h-A=B_0$, respectively. Slices of dimension zero are allowed.

\Ss{Stacking the blocks}
Define $V_{gj}:\C^h\to\C^A\oplus\C^{B_0}$ as follows.
\begin{itemize}\setlength{\itemsep}{1.6pt}\setlength{\parsep}{1pt}
 \item On $\ran R_{gj}$ use any isometry onto the $j$th high slice times $\sqrt{3q_\hi}$.
 \item On its orthogonal complement use an isometry onto the $j$th low slice times $\sqrt{3q_\lo}$ if $B_0>0$. At the top use zero on this complement.
\end{itemize}
Stack these six maps vertically into $V$. For $B_0>0$,
\[
 V^*V=\sum_{g,j}3\big(q_\hi R_{gj}+q_\lo(I-R_{gj})\big)
      =\frac6h(Aq_\hi+B_0 q_\lo)I=I .
\]
At the top the first term alone gives $6Aq_\hi I/h=I$. Hence $P_i=VV^*$ is a rank-$h$ projection. The sum $\sum_j V_{gj}V_{gj}^*$ is $3q_\hi I$ on the high space and $3q_\lo I$ on the low space, with zero cross terms, by the orthogonal domain decomposition and the slices. This proves (10).

\Ss{Entropy of these states}
Let $z_i$ be a uniformly sampled eigenvalue of $Z_i$ with multiplicity. Its values are $t+\delta_i$ and $-s+\delta_i$ with $\delta_i=(s+t)e_i$. Multiplying $C,C'$ on the left by $\operatorname{sign}D_0$ gives Hermitian matrices $|D_0|(I+Z)$ and $|D_0|(Z-I)$ since $|D_0|$ commutes with $Z$. On level $i$ their eigenvalues are $r^i(z_i+1)$ and $r^i(z_i-1)$.

The trace in (10) gives $m_i\mathbb E z_i=A\sigma_\hi+B_0\sigma_\lo$. Pair the low contribution of $n_j$ at level $j$ with its high contribution at level $j+1$. Since $r^2\sigma_\hi+\sigma_\lo=0$ and $4r^2\sigma_\hi\log r^2=d(r^2+1)$,
\[
 \sum_i r^{2i}m_i\mathbb E z_i=0,\qquad
 \sum_i 4r^{2i}m_i\log(r^{2i})\,\mathbb E z_i=d\sum_i r^{2i}m_i .
\]
Use $F(wx)=w^2 F(x)+w^2 x^2\log w^2$ and (4) in the entropy difference. The first sum cancels both the linear term of (4) and the cross term in the input norm. The second sum cancels the constant $d$. The exact result in nats is
\[
 c-\Delta=\frac{\sum_{i=0}^{N+1}r^{2i}m_i\,\mathbb E B(z_i)}
                  {\sum_{i=0}^{N+1}r^{2i}m_i\,\mathbb E(1+z_i^2)}.  \tag{13}
\]
\pageend{iso}

\sect{9}{How close finite memories can get}
The scalar bounds in (5) give $t+s<5.201$ and $1/18-p_\lo<0.04409$. Thus (11) and (12) imply the following bounds with $n=n_N$.
\[
\begin{array}{lccc}
\toprule
\text{Level}&m_i&\text{Bound on }|e_i|&\text{Bound on }|\delta_i|\\
\midrule
0&3&0.04409&0.230\\
1\le i\le N&n_{i-1}+n_i& (3/2)\,0.04409/m_i&0.345/m_i\\
N+1&n&1/(12n)&0.434/n\\
\bottomrule
\end{array}
\]
Every displacement is less than $0.230$. On neighborhoods of radius $0.230$ around $t$ and $-s$,
\[
 \frac1{13}<\left|\frac{z+1}{z-1}\right|<13,\qquad
 |B''(z)|=\left|2c-4\log\left|\frac{z+1}{z-1}\right|\right|<14 .
\]
Since $B=B'=0$ at both contacts, Taylor's theorem yields $0\le B(z_i)\le7\delta_i^2$.

\Ss{Summing the levels}
Multiply both numerator and denominator of (13) by $n/r^{2(N+1)}$. At the bottom use $n\le3\cdot2^N$. In the interior use $n/m_i\le n/n_i\le2^{N-i}$ and hence
\[
 \sum_{i=1}^N\frac{n}{m_i} r^{-2(N+1-i)}
   \le\sum_{j\ge0}\frac{2^j}{11^{j+1}}=\frac19 .
\]
The scaled numerator is thus less than
\[
 7\left(\frac{9(0.230)^2}{11}+\frac{(0.345)^2}{9}+(0.434)^2\right)<1.72 .
\]
For the denominator, keep only the top level. The probability of the larger eigenvalue is $h/(6n)\in[1/9,1/6]$, and $|\delta_{N+1}|<0.145$. The resulting lower bound on the scaled denominator is
\[
 n^2\big(1+(4.442)^2/9+5(0.467)^2/6\big)>3.35n^2 .
\]
Since $\log2>0.69$, this gives $0<(c-\Delta)/\log 2<0.75/n^2$. Letting $N$ grow proves sharpness.

\card{\textbf{Any cap.} For integer $M\ge6$ choose the largest $N$ with $D_*\le M$. If $N\ge1$ the next dimension is $D_*+2n_{N+1}<(6.35+3.6)n<10n$. For $N=0$ it is $18<10n$ as well. Thus $M<10n$ and $K-K_M<75/M^2$ bits. Strict positivity follows from Section 5.}
\pageend{rate}

\sect{10}{Proof of the contact inequality}
For $\lambda>4$ define $h(z)=(g(z)-\lambda z+d)/(1+z^2)$. For $z\ne\pm1$ write
\begin{align*}
 L_d(z)&=4\log|z^2-1|-\frac{4(z^2+1)-2dz}{z^2-1},\\
 C_d(z)&=2\log\left|\frac{z+1}{z-1}\right|+\frac{4z-d}{z^2-1}.
\end{align*}
Direct differentiation gives
\begin{align*}
 h'(z)&=\frac{(1-z^2)(L_d(z)-\lambda)}{(1+z^2)^2},&
 h(z)\big|_{L_d(z)=\lambda}&=C_d(z),\\
 L_d'(z)&=\frac{(8z-2d)(z^2+1)}{(z^2-1)^2},&
 C_d'(z)&=-\frac{z}{1+z^2}L_d'(z).
\end{align*}
Also $h$ is continuously differentiable at $z=\pm1$ with $h'(\pm1)=2\mp d/2>0$ and tends to zero as $z\to\pm\infty$.

\Ss{The only two maxima}
We have $0<d<1$. On $(-\infty,-1)$, $L_d$ decreases from $+\infty$ to $-\infty$. On $(1,\infty)$ it increases from $-\infty$ to $+\infty$. On $(-1,1)$ it decreases from $+\infty$ to its minimum at $d/4$ and increases to $+\infty$, with $L_d(0)=4$. Hence $h$ has two local minima, to the left of $-1$ and between $0$ and $1$. Its two local maxima occur at $-s\in(-1,0)$ and $t>1$ satisfying
\[
                L_d(-s)=\lambda=L_d(t).
\]
In particular $h(-s)>h(0)=d$. The positions $t,s$ are smooth increasing functions of $\lambda$, by the signs of the derivatives.

At a stationary point $z$ the derivative of its height with respect to $\lambda$ is $-z/(1+z^2)$. Consequently $C_d(t)-C_d(-s)$ is strictly decreasing in $\lambda$. Section 11 brackets a crossing. At that unique crossing the two maxima agree at $c=C_d(t)=C_d(-s)>0$. These observations prove (4), including the exact equality cases.

\card{\textbf{Definition without rounding.} Determine $r$ by Section 2, then $d=8\ell r/(r^2-1)$. Take the unique solution just described of
\[
 L_d(t)=L_d(-s)>4,\qquad C_d(t)=C_d(-s),\qquad t>1,\quad 0<s<1 .
\]
The answer in bits is $C_d(t)/\log2$.}
\pageend{scalar}

\sect{11}{Rational brackets for the constants}
Here are short brackets for the strict inequalities in the proof. The accompanying script \texttt{triples.py} also repeats the argument in much narrower intervals for the decimal values. All decimal endpoints in the tests below denote exact rational numbers.

Put $r_\pm=3.319050142237\pm10^{-11}$. At $r_-$ the quantity $(r^2+1)/(r^2-1)-\log r$ exceeds $4\cdot10^{-12}$, and at $r_+$ it is below $-4\cdot10^{-12}$. Thus $r_-<r<r_+$. The function $4r/(3(r^2-1))$ is decreasing there. Its values at $r_+$ and $r_-$ bracket $d$.

\Ss{Bracketing the crossing}
Write
\[
 T=4.58759994955,\qquad S=0.61283800182,\qquad
 T_\pm=T\pm 32\cdot10^{-9},\qquad S_\pm=S\pm10^{-9}.
\]
At both endpoints of the interval for $d$ one obtains
\begin{align*}
 4&< L_d(T_-)<L_d(-S_-)<L_d(T)<L_d(-S_+)<L_d(T_+),\\
 &\hspace{26mm} C_d(-S_-)<C_d(T)<C_d(-S_+).
\end{align*}
All consecutive gaps exceed $4\cdot10^{-9}$. The tests are affine in $d$, so they hold throughout its bracket.

At $\lambda=L_d(-S_-)$ the positive contact lies below $T$. Its height exceeds $C_d(T)$, which exceeds the height at $-S_-$. At $\lambda=L_d(-S_+)$ both comparisons reverse. Thus there is a crossing with $T_-<t<T_+$ and $S_-<s<S_+$. Substitution in Sections 2 and 10 gives all the stated open intervals.

\Ss{Checking the logarithms}
Reduce a positive log argument by a power of two into $[1,2]$. For any $x$ in that interval write $v=(x-1)/(x+1)$. The convergent series for the inverse hyperbolic tangent gives
\[
 0\le\log x-2\sum_{j=0}^{21}\frac{v^{2j+1}}{2j+1}
 \le\frac{2v^{45}}{1-v^2}\le3(1/3)^{45}.
\]
Use the same formula for $\log 2$. This is enough to reproduce the displayed strict tests. The integer implementation for the longer brackets uses 136 terms with outward rounding on the grid $10^{-120}$.

\muted{No root finder or floating-point logarithm is needed to check the bounds. The rational centers can be proposed by ordinary numerical methods.}
\pageend{bracket}

\sect{12}{Reproducible checks}
\Ss{An integer gate on the physical indices}
Place the two indicator vectors $\sqrt3\,u,\sqrt3\,v$ in a matrix $B_*$ of size $36\times2$. In the computational basis the integer numerator of the gate is
\[
 G=37I_{36}+B_*
 \begin{pmatrix}-24&4\\-4&-24\end{pmatrix} B_*^{\mathsf T}.
\]
Since $B_*^{\mathsf T}B_*=3I_2$, direct multiplication gives $G^{\mathsf T}G=37^2I_{36}$. The integer check is in \texttt{triples\_states.py}.

\Ss{Applying the gate to actual states}
Run the script with argument \texttt{6}. For $N=0,\ldots,6$ it constructs the projections, isometries and coefficient matrices of Sections 6--8. It normalizes $C$ and reshapes it into a pure-state tensor with two physical indices and two memory indices. Contracting the physical indices with $G/37$ leaves the memory indices intact. The script computes the entropy before and after by separate singular value decompositions.

\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
$D_*$&Input entropy&Output entropy&Net gain&Gap to $K$\\
\midrule
6&1.6372504393&4.1849691112&2.5477186719&$1.9562\cdot10^{-2}$\\
18&2.8270862320&5.3892232797&2.5621370478&$5.1436\cdot10^{-3}$\\
36&3.4538245073&6.0208774136&2.5670529063&$2.2772\cdot10^{-4}$\\
66&4.1656775910&6.7319084746&2.5662308836&$1.0497\cdot10^{-3}$\\
114&4.8534269516&7.4204737118&2.5670467602&$2.3387\cdot10^{-4}$\\
192&5.5557441226&8.1230062615&2.5672621389&$1.8490\cdot10^{-5}$\\
318&6.2467993863&8.8140697543&2.5672703680&$1.0261\cdot10^{-5}$\\
\bottomrule
\end{tabular}
\end{center}
\muted{All entropies and gains in bits. Each memory has dimension $D_*$ and each lab has dimension $6D_*$. These are individual inputs, rounded for display.}

The simulated outputs differ from the normalized $O_0-D_0$ by less than $3\cdot10^{-16}$ in Hilbert--Schmidt norm in the recorded runs. The gains agree with the two-point spectral calculation to within $2\cdot10^{-11}$ bits. The code also checks 210 further complex inputs including unequal memory dimensions.

Rounding of ranks can cause the gain to fall from one witness to the next. The capped optimum $K_M$ is nondecreasing, since a state using less memory can always be padded with zeros.

\card{\textbf{Scope of verification.} Rational certificates enclose the constants. The simulations test signs, partial traces and normalization. The strict bound for every finite memory follows from Sections 2--5. The formal check is described in Section 16. Minimal active dimensions and the asymptotically optimal rate for this rational gate remain open here.}
\pageend{physical}

\sect{13}{The exact interval of attainable gains}

Write $g(\psi)=E(U\psi)-E(\psi)$, suppressing the identity operators on the two memories. Let $\mathcal G_{m,n}$ be the set of gains of unit vectors with $\dim a=m$ and $\dim b=n$. Dimensions are positive integers. All quantities in this section are in bits.

\card{\textbf{Corollary.} There is a number $0\le c_{m,n}<K$ for each pair of dimensions such that
\[
 \mathcal G_{m,n}=[-c_{m,n},c_{m,n}],\qquad
 \bigcup_{m,n\ge1}\mathcal G_{m,n}=(-K,K).
\]
In particular, every interior value is attained exactly. For $M\ge6$,
\[
 [-K+75/M^2,\, K-75/M^2]\ \subseteq\ \mathcal G_{M,M}.
\]}

\Ss{Reversing the sign without changing the dimensions}
Let $J$ multiply the first three computational basis states of Bob's active system by $-1$ and leave the other three fixed. On $(u,v)$ it acts as $\diag(-1,1)$ and it preserves the orthogonal complement of their span. Directly from the rotation,
\[
 UJ=JU^\dagger,\qquad UJU=J .
\]
Since $J$ is local, $E(J\psi)=E(\psi)$ and $E(JU\psi)=E(U\psi)$. It follows that
\[
 g(JU\psi)=E(J\psi)-E(JU\psi)=-g(\psi).
\]
Thus the strict upper bound also rules out the lower endpoint.

\Ss{Filling all intermediate values}
At fixed dimensions the unit sphere is compact. The entropy is continuous, using $0\log 0=0$. The maximum $c_{m,n}$ therefore exists, and the reflected input gives the minimum $-c_{m,n}$. If the maximum is zero, symmetry gives the singleton $\{0\}$. Otherwise let $\psi_+$ and $\psi_-$ realize the two extrema. For $0\le t\le1$ set
\[
 w_t=(1-t)\psi_++t\psi_-,\qquad \psi_t=w_t/\|w_t\|.
\]
The numerator cannot vanish, since the two unit vectors would then differ only by a phase and have equal gains. Continuity of $g(\psi_t)$ proves the closed-interval assertion.

For $|x|<K$, choose a finite input with gain greater than $|x|$. The same dimensions suffice for $x$ by the preceding argument. Conversely, the strict bound and sign reversal exclude all $|x|\ge K$. Finally, zero padding gives $c_{M,M}=K_M$. The estimate in Section 9 proves the stated inclusion.
\vfill
\muted{Formal statements and proofs are in \path{RangeStatement.lean} and \path{GainRange.lean}.}
\pageend{interval}

\sect{14}{A witness with three-level memories}

\card{\textbf{A small instance.} The parties can realize every gain in
\[
             [-2.559248,\,2.559248]\ \text{bits}
\]
using a three-dimensional memory. The following input has 24 nonzero amplitudes. It gives a lower bound on $c_{3,3}$, with no claim of optimality.}

\Ss{Applying the gate}
Order the 18 indices of each laboratory by $(i,a)$, with $0\le i<6$, $0\le a<3$. In this space put $q=\sum_{a=0}^2\ket{a,a}$, so $q^\dagger q=3$. Define the amplitude matrix
\[
 C(s,t,r)=(sI_9\oplus rI_9)+tqq^\dagger,\qquad
 \psi=C(34,138,9)/459 .
\]
The off-diagonal part of $qq^\dagger$ adds six entries to the 18 diagonal ones. For fixed memory indices $a,b$ the two sums over equal active indices are $(3s+t)\delta_{ab}$ and $3r\delta_{ab}$. Acting only on the active indices therefore gives
\[
 37\,U[C(s,t,r)]=C(-35s-24t+12r,\ 37t,\ -35r-12s-4t).
\]
The output is $\phi=C(-4394,5106,-1275)/16983$.

\Ss{Two reduced spectra}
On the line spanned by $q$, its orthogonal complement in the first block, and the second block, $C$ has eigenvalues $s+3t,s,r$, respectively. Squaring the normalized values gives the following spectra for Alice.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{crr}
\toprule
Multiplicity & Input eigenvalue & Output eigenvalue\\
\midrule
$1$&$200704/210681$&$119333776/288422289$\\
$8$&$1156/210681$&$19307236/288422289$\\
$9$&$81/210681$&$1625625/288422289$\\
\bottomrule
\end{tabular}
\end{center}
Both columns sum to one with multiplicities. Their entropies are approximately $0.4355790863$ and $2.9948271485$ bits. Outward rounding gives
\[
 g(\psi)\in [2.559248062163301247,\,2.559248062163301248]\ \text{bits}.
\]
\Ss{Certifying the last digit}
For each eigenvalue $p$ write $1/p=2^k y$, with $1\le y\le2$, and let $z=(y-1)/(y+1)$. The sum $2\sum_{j=0}^{23}z^{2j+1}/(2j+1)$ bounds $\log y$ from below. The remainder is at most $2z^{49}/[49(1-z^2)]$. The same bounds at $y=2$ enclose $\log 2$. All operations are rational. Section 13 now supplies the entire claimed interval.
\vfill
\muted{Run \texttt{python3 -IB witness.py} to check the gate action, the spectra and the enclosure.}
\pageend{example}

\sect{15}{Prior work and scope}
\refrow{1}{C.~H.~Bennett, A.~W.~Harrow, D.~W.~Leung and J.~A.~Smolin.
\URL{https://doi.org/10.1109/TIT.2003.814935}{On the capacities of bipartite Hamiltonians and unitary gates}.
IEEE Trans.\ Inf.\ Theory \textbf{49} (2003).
See \URL{https://arxiv.org/pdf/quant-ph/0205057v4\#page=24}{preprint, Section 8.1} for the dimension question.}
\refrow{2}{A.~W.~Harrow.
\URL{https://arxiv.org/pdf/quant-ph/0512255v1}{Applications of coherent classical communication and the Schur transform to quantum information theory}.
MIT thesis (2005), pp.~57--58, Eq.~(2.8) and discussion.}
\refrow{3}{N.~Linden, J.~A.~Smolin and A.~Winter.
\URL{https://doi.org/10.1103/PhysRevLett.103.030501}{The entangling and disentangling power of unitary transformations are unequal}.
Phys.\ Rev.\ Lett.\ \textbf{103}, 030501 (2009).
See \URL{https://arxiv.org/pdf/quant-ph/0511217v1\#page=1}{preprint p.~1, Eq.~(2) and following text}.}
\refrow{4}{L.~Chen and L.~Yu.
\URL{https://doi.org/10.1103/PhysRevA.94.022307}{Entangling and assisted entangling power of bipartite unitary operations}.
Phys.\ Rev.\ A \textbf{94}, 022307 (2016).
See \URL{https://arxiv.org/pdf/1604.05788v4\#page=15}{Section VI.A} and the hypotheses of Proposition 19.}
\refrow{5}{O.~Hein\"avaara.
\URL{https://doi.org/10.1007/s00222-024-01309-6}{Tracial joint spectral measures}.
Invent.\ Math.\ \textbf{239}, 505--526 (2025).
\URL{https://arxiv.org/pdf/2310.03227v1\#page=2}{Theorem 1.4 and Eq.~(3)} provide the common positive measure used in Section 3.}
\refrow{6}{C.~Esteban.
\URL{https://doi.org/10.5281/zenodo.25420073}{The Eleven--Twelve Transition in Schur Multiplier Amplifications}.
Zenodo, second edition (19 Dec 2026). The sign flip gives nonattainment for Schatten exponents $4,4/3$ at orders $N\ge12$. Entropy gain involves the derivative at $2$. A norm gap at $4$ alone gives no such derivative gap.}
\refrow{7}{S.~A.~Kruglyak, V.~I.~Rabanovich and Yu.~S.~Samoilenko.
\URL{https://www.mathnet.ru/eng/faa201}{On sums of projections}. Funct.\ Anal.\ Appl.\ \textbf{36}, 182--195 (2002). Related uses in quantum information include L.~Eriksson,
\URL{https://airr.science/papers/ARR-2026-6SCAH52VJ09XG9FD/}{Quantum reverse Fano inequalities and the dimension of memory} (24 Dec 2026).}

\refrow{8}{Y.-G.~Yang and C.~Qian. \URL{https://arxiv.org/pdf/2612.25533v1\#page=37}{Schmidt rank and the attainment of maximal Bell violations}, Section 7.2 (2026). M.~Gao, T.~Yu and L.~Zhi. \URL{https://arxiv.org/pdf/2612.09484v2\#page=55}{The synchronous Tsirelson's problem for binary measurements}, p.~55 (2026).}

\Ss{What the construction changes}
Reference \src{6} inspired the initial gate search. The five projections used before the split in Section 7 have a cyclic counterpart in \src{8} for coprime parameters. Here a rotation of two maximally entangled vectors fixes the partial traces of a low-rank projection. The smallest spectral level gives a rank contradiction. Splitting one projection in two supplies the isometries required for the finite approximants.

Qiu, Song and Chen state attainment in \URL{https://arxiv.org/pdf/2410.15253v1\#page=4}{Proposition 8 of v1}. Its \URL{https://arxiv.org/pdf/2410.15253v1\#page=10}{proof} fixes both reference dimensions. The \URL{https://inspirehep.net/literature/2841664}{abstract} of \URL{https://doi.org/10.1103/PhysRevA.111.022407}{Phys.\ Rev.\ A \textbf{111}, 022407 (2025)} mentions attainment without specifying these dimensions. Z.~He, \URL{https://worldresearchstate.com/research/papers/WRS-P006284/v/1/paper.pdf\#page=4}{Entropy interpolation, equality of gate powers and exact LOCC cost gaps}, p.~4 (2026), also distinguishes this question from simultaneous saturation of gate powers.

\muted{The comparison concerns the cited versions. It makes no claim to priority.}
\pageend{refs}

\sect{16}{Comparisons and formal verification}
\Ss{The role of the dimension bound}
References \src{1}--\src{4} concern the union over finite dimensions. In particular \src{3} asks about a finite-dimensional maximizer just after Eq.~(2).

In the public preprint of Qiu, Song and Chen cited in Section 15, the proof of Proposition 8(i) takes a convergent subsequence in a fixed finite tensor product. This compactness argument needs a common dimension bound along the optimizing sequence. This observation concerns the cited preprint, without presuming the argument in the final journal text. The separate simultaneous-equality question in Section VI.B of \src{4} has different hypotheses.

\Ss{A varying gate and a fixed gate}
A.~Sadhu, \URL{https://raw.githubusercontent.com/Alphoenixx/preprints/a8a1837e224e80a3fb308dc29d162c08c7cfcedd/preprints/Uncomputable-Capacities-of-Bipartite-Unitaries-December-30-2026/paper.pdf\#page=2}{\emph{Uncomputable Capacities of Bipartite Unitaries}} (30 Dec 2026), uses the same objective. Theorem D reports that no computable ancillary bound suffices uniformly in the gate size, even for one ebit of error. The size varies. \URL{https://raw.githubusercontent.com/Alphoenixx/preprints/a8a1837e224e80a3fb308dc29d162c08c7cfcedd/preprints/Uncomputable-Capacities-of-Bipartite-Unitaries-December-30-2026/paper.pdf\#page=29}{Page 29} asks about nonattainment for a fixed diagonal sign gate. Our six-label gate is a rotation. The fixed rotation here has a quantitative approximation bound.

\Ss{Trace inequalities and earlier applications}
\URL{https://arxiv.org/pdf/2611.40180v1\#page=5}{Dong et al., Eqs.~(S5)--(S8)} (Nov 2026) bound entanglement loss in a local measurement by differentiating at Schatten exponent two. A \URL{https://github.com/the-omega-institute/trureturing/pull/38171.diff}{public follow-up, lines 9--19} (Dec 2026) already combines Hermitian dilation, a common measure from \src{5}, squared-radius weighting, differentiation and fourth moments to study equality. There the comparison involves the conditional branches of a measurement. Here the entropy difference is between the input and output of a fixed unitary. The logarithmic mixed trace in Section 4 and the two unequal contacts are central to the proof.

\URL{https://airr.science/papers/ARR-2026-5ZBXYA4VE4877APK/versions/v1/}{Eriksson, Theorem 2.1 and pp.~6--7} uses the common measure for conditional reflections $(1+\theta)E-\theta I$ with $0<\theta<1$. See also \URL{https://hexagonmath.org/pdf/2612.00960v3\#page=24}{Arhancet and Gonz\'alez-P\'erez, Question 9.1}, on finite amplification of Schur multipliers.

\Ss{Verification and reproducibility}
The statements in \path{Question.lean} and \path{RangeStatement.lean} define the gain directly on complex arrays. The Lean theorem \path{GateQuestion.full} combines nonattainment and the exact range. The proof includes the power identity used in (6). The separate four-index formulation includes \path{Physical.no_optimizer}.

The independent nanoda replay of the exported proof terms checks 54,952 declarations including dependencies. This checks the formal statements as encoded. The decimal enclosures and the example in Section 14 have separate rational certificates.
\vfill
\muted{\URL{https://github.com/DamienHarry/entanglement-without-a-maximum}{Source, proof export and reproducible examples}\quad / \quad \URL{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}
\pageend{precedents}
\end{document}